\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[hidelinks,pdfauthor={Robert Barritz},pdftitle={The sharp height-three cutoff for P-partition uniqueness}]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\newtheorem{theorem}{Theorem}[section]

\PaperTitle{The sharp height-three cutoff for $P$-partition uniqueness}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{8 November 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
For naturally labeled posets of Greene shape $(3,2,2,1^k)$, the $P$-partition
generating function distinguishes all orders up to isomorphism exactly when
$k\leq4$. At the eleven-element shape $(3,2,2,1^4)$, the uppermost maximum
antichain leaves a four-element marked core. An exhaustive enumeration of its
attachments yields 143,069 isomorphism classes, separated by three exact
specializations. Common padding by isolated vertices transfers this lower bound to all
smaller $k$. The twelve-element pair from the author's companion preprint
gives equality at $k=5$.
\end{abstract}
\PaperAssuranceStatus{The cutoff theorem is provisional. Two independently
implemented checks agree on the complete eleven-element list and its exact
evaluations. They share the four-element reduction and the marked-core
input. The reduction to that list and the padding deductions are
given as written proofs. No human mathematician has examined the
mathematics. The claim-level verification assessment of those deductions
and their correspondence to the programs is still open.}

\section{Introduction}
For a naturally labeled finite poset $P$, let
\[
 K_P(\mathbf x)=\sum_{f}\prod_{v\in P}x_{f(v)},
\]
where $f:P\to\mathbb Z_{>0}$ is weakly order preserving. Natural labels
increase along strict comparisons, so this series depends only on the order.
Write $c_r(P)$ for the maximum size of a union of $r$ chains, with $c_0(P)=0$.
The Greene shape $\operatorname{sh}(P)$ has parts $c_r(P)-c_{r-1}(P)$,
with trailing zeros omitted. Its first part is the height and its number of
parts is the width \cite{Greene,LW}.

Liu and Weselcouch show that $K_P$ determines the Greene shape
\cite[Corollary~3.12]{LW}. Their classification leaves the family
$(h,2,2,1^k)$ open. Their collision constructions apply to shapes containing
$(3,3,1)$ or $(2,2,2,2)$ \cite[Theorem~5.5]{LW}. Their nearly-hook uniqueness
theorem concerns $(h,2,1^k)$ \cite[Theorem~4.15]{LW}.
The author's companion preprint gives connected collisions for $h\geq3$
and $k\geq5$, leaving smaller $k$ and minimum size open
\cite[Theorem~1 and Section~5.1]{Seed}.
We determine the cutoff for $h=3$.

\begin{theorem}\label{thm:cutoff}
For each integer $k\geq0$, among naturally labeled finite posets of Greene
shape $(3,2,2,1^k)$, a pair of nonisomorphic posets with equal $P$-partition
generating functions exists if and only if $k\geq5$.
\end{theorem}

The lower bound rests on one exhaustive check. At $k=4$ the width is seven
and the order has eleven vertices. We remove a canonically chosen
seven-vertex antichain, enumerate all attachments to the remaining four
vertices, and compare the resulting orders globally. The check includes
disconnected orders and isolated vertices. Section~\ref{sec:padding} transfers the
finite result and gives the upper bound.

\section{The four-element core}\label{sec:core}
Use the maximum antichain $A$ whose ideal contains every maximum antichain,
as in Liu and Weselcouch \cite[Lemma~4.10]{LW}. We call it the uppermost
maximum antichain. To recall the argument, partition the order into
$w$ chains by Dilworth's theorem, where $w$ is the width. Each maximum
antichain chooses one point in each chain. The coordinatewise higher choice
of two such antichains is an antichain. If its choices on distinct chains
satisfy $x<y$, the original antichain supplying $y$ has its choice on the
other chain at or below $x$, a contradiction. Taking successive higher
choices gives a maximum antichain whose generated order ideal contains every
maximum antichain. This property characterizes $A$ uniquely and hence
independently of the chain partition.

Each outside vertex is comparable to $A$ by maximality and cannot be both
below and above $A$. In the induced complement $C$, let $L$ consist of
the vertices below $A$. Any core predecessor of a vertex in $L$ also
lies below $A$, so $L$ is an ideal of $C$. Its complement $U$ consists
of the vertices above $A$. At $k=4$ we have $|C|=4$. An attachment is a vertex of $A$ with
specified lower neighbors $D\subseteq L$ and upper neighbors $E\subseteq U$.
An attachment below a vertex of $L$ or above a vertex of $U$ would be
comparable to another element of $A$. Thus $(D,E)$ records every strict
comparison of the attachment with $C$. The pair $(D,E)$ is legal
precisely when $D$ is a down-set of $C$, $E$ is an up-set of $C$, and
$d<e$ in $C$ for every $d\in D$ and $e\in E$. These are exactly the
transitivity conditions involving one new vertex. Several legal
attachments can coexist: a transitivity condition involving two distinct
attachments would have to pass from one to the other through a core
vertex, which would have to lie in both $U$ and $L$. Empty $D$ and $E$
give an isolated vertex (an isolate).

For a core antichain $B$, let $N(B)$ be the number of attachments incident
to $B$ by a strict comparison. The largest antichain meeting $C$ in $B$
has size $|B|+w-N(B)$. Consequently width $w$ and the uppermost condition
are equivalent to
\begin{equation}\label{eq:width}
 N(B)\geq |B| \quad\text{for all core antichains } B,\qquad
 N(B)>|B| \quad\text{if }B\cap U\ne\varnothing.
\end{equation}
Indeed, the first inequality gives width $w$ because $A$ itself has size
$w$. Each core vertex must then meet an attachment, by maximality of $A$.
The second inequality ensures every maximum antichain lies in $L\cup A$,
the ideal of $A$. Conversely, at width $w$, the weak inequalities already
hold. If $N(B)=|B|$ for some $B$ meeting $U$, adjoining every attachment
incomparable to $B$ gives a maximum antichain outside that ideal. Thus
the uppermost condition forces the strict inequalities.

To generate the representatives, take one core for each isomorphism
class of pairs $(C,L)$. A linear extension of the core can put $L$ first.
We can therefore list the strict orders among subsets of the six forward
pairs on four points and quotient by permutations preserving the two
sets $L$ and $U$. For each core take every multiset of seven legal attachments, keep
those satisfying \eqref{eq:width}, and keep the least sorted tuple of
attachment masks in each orbit under the marked-core automorphisms.
An order isomorphism sends the canonical $A$ to its counterpart and
restricts to a marked-core isomorphism. Conversely, a marked-core
isomorphism carrying one attachment multiset to another extends to
the orders by matching vertices of each type. Thus this orbit step gives
one representative per order.

Finally retain the orders of height three with no two disjoint three-chains.
This is exactly the shape test at width seven and order eleven. Height
three gives first part three, and a union of two chains can have size six
only if they are disjoint three-chains. Excluding this forces the second
part to be at most two. The six remaining parts sum to eight, so they
are two twos and four ones. The target shape conversely implies the chain
conditions. The implementation visits 101 marked cores and 1,526,182
multisets before filters. The accepted set has 143,069 representatives,
including 46,856 with isolates. An independent core enumeration and
attachment replay check the exact order set.

\section{Separating the eleven-element orders}\label{sec:separation}
For a finite list of positive integer weights, substitute these values for
the first variables in $K_P$ and zero for all the others. Distinct integer
values imply distinct series. To compute a value, first assign weakly
order-preserving colors to $C$. For an attachment $(D,E)$, the allowed colors
run from the largest color on $D$ to the smallest color on $E$, with the
ends of the color list used for empty sets. Take the sum of the weights on
that interval. The assignments to different attachments are independent
given the core colors. Multiply the interval sums and the weights on $C$,
then sum over the core colorings. An empty interval contributes zero.

The second implementation uses prefix ideals of $P$. After a set $I$ has
received colors from an initial segment of the palette, extending by the
next color of weight $x$ to an ideal $J\supseteq I$ multiplies the weight
by $x^{|J\setminus I|}$. Sum over all $I$ and retain only ideals after
each color. Each weakly order-preserving map corresponds to one such
sequence, including repeated ideals for unused colors. The largest
palette sum is 39, so even the unrestricted weighted sum is at most
$39^{11}<2^{64}$. This gives an exact independent calculation for every
evaluation in Table~\ref{tab:palettes}.

\begin{table}[htbp]
\centering
\begin{tabular}{lrrr}
\toprule
Weights & Orders evaluated & Orders still tied & Pairs still tied\\
\midrule
$(1,2,4)$       & 143,069 & 3,278 & 1,691\\
$(2,3,5,7)$     &   3,278 &     4 &     2\\
$(3,5,7,11,13)$ &       4 &     0 &     0\\
\bottomrule
\end{tabular}
\caption{Global refinement by exact integer evaluations. A later row
refines each unresolved class from the preceding row.}
\label{tab:palettes}
\end{table}

The first evaluation compares the entire list. Later stages compare
only orders still tied in all earlier evaluations, across different
core types as needed. The replay checks that the input to each stage is
exactly the surviving set from the previous one. The last two pairs were
also separated by full coefficient checks. Their monomial coefficients
are $705$ and $706$ at $(1,2,4,4)$, and $533$ and $534$ at $(1,2,5,3)$. Thus every distinct representative has a different series.

\section{Transferring the bound}\label{sec:padding}
The disjoint-union shape formula is stated in the proof of
\cite[Theorem~5.5]{LW}. For an isolated vertex $z$, a union of $r$ chains
either omits $z$ or uses one singleton chain for it. Thus
\[
c_r(P\sqcup\{z\})=\max\{c_r(P),c_{r-1}(P)+1\}.
\]
For $r\leq w$ the $r$th Greene part is positive, so this equals $c_r(P)$.
At $r=w+1$ it equals $|P|+1$. Hence an isolated vertex appends a part of
size one. An isolate multiplies $K_P$ by $\sum_i x_i$.
Adding the same number of isolates to two orders preserves their
nonisomorphism: an isomorphism after padding would give both the same
original isolate count and isomorphic orders after deleting all isolates.
If a collision occurred with $k<4$, padding by $4-k$ isolates would
contradict Section~\ref{sec:separation}. Shape invariance
\cite[Corollary~3.12]{LW} also rules out an equal series from a naturally
labeled order of another shape.

\newpage
For the other direction, take the pair in the author's companion preprint
\cite[Table~1]{Seed}. In both orders the core is $\ell<u_1,u_2,u_3$, with the
three upper vertices incomparable. The other eight vertices form an
antichain. Table~\ref{tab:seed} gives the marked and unmarked counts for
each set of upper neighbors. A marked vertex is above $\ell$, and an
unmarked vertex is incomparable with $\ell$. The listed relations are
all the strict comparisons.

\begin{table}[htbp]
\centering
\begin{tabular}{lcc}
\toprule
Upper neighbors & $P$ & $Q$\\
\midrule
$\{u_1\}$ & $(0,1)$ & $(0,0)$\\
$\{u_2\}$ & $(0,0)$ & $(1,0)$\\
$\{u_3\}$ & $(1,0)$ & $(0,1)$\\
$\{u_2,u_3\}$ & $(0,2)$ & $(0,1)$\\
$\{u_1,u_3\}$ & $(1,0)$ & $(2,0)$\\
$\{u_1,u_2\}$ & $(2,1)$ & $(1,2)$\\
\bottomrule
\end{tabular}
\caption{The twelve-element seed. Each entry counts marked and unmarked
vertices, in that order.}
\label{tab:seed}
\end{table}

The marked and unmarked attachment counts below $u_1,u_2,u_3$ are
$(3,2),(2,3),(2,2)$ in both orders. An antichain using an upper vertex
therefore omits at least four attachments and can add at most three
upper vertices. One containing $\ell$ has at most five vertices.
The eight attachments are the unique maximum antichain. An isomorphism
would preserve it, fix $\ell$ in the core, and fix the three distinct
upper count pairs. The different singleton rows then rule out an
isomorphism. A three-chain exists, every three-chain uses $\ell$, and
there is no four-chain. At width eight and size twelve, the same
chain-union argument gives shape $(3,2,2,1^5)$.

Equality follows from the conditional coloring identity in
\cite[Section~3]{Seed}. It can also be checked directly from
Table~\ref{tab:seed}: the monomial coefficient at a composition is the
number of chains of ideals from the empty to the full ideal with
successive size differences given by that composition. The integrity
checker binds the published witness table to the archived seed orders
in \nolinkurl{full_k_results.json} used by the primary and replay checks.
The primary recomputes nonisomorphism and equality in both bases,
with $2^{11}$ coefficients per vector. The replay checks both shapes.
For every $k\geq5$, pad both orders by $k-5$ isolates.

\newpage
\section{Scope, further extensions, and assurance}
\subsection{Scope and further directions}
The cutoff concerns naturally labeled posets of Greene shape
$(3,2,2,1^k)$. Other height-three shapes and the smaller-$k$ cases at
greater height remain separate questions. The published connected-family
extension \cite{Seed} has its own assurance.

\subsection{Research standard, status and verification}
The author follows his published \emph{AI Assisted Mathematical Research
Public Release Standard} (AIM-R), version 2.6, editorial edition 2
\cite{AIMR}. Theorem~\ref{thm:cutoff} is a candidate theorem. At $k=4$,
the exhaustive exact computation separates all 143,069 representatives
in the target shape. Independent implementations check the enumeration
and evaluations. At $k=5$, the checks verify the shape, nonisomorphism
and equality of the displayed seed. The general result also relies on
the written completeness and isolate-transfer arguments. Their coverage
and correspondence to the executable checks remain open at the
established-status threshold.

\subsection{AI assistance and actual human assessment}
OpenAI Codex developed the enumeration and verifiers, carried out the
internal mathematical examinations, and prepared the manuscript.
Claude (Anthropic) provided substantive adversarial review of the earlier
manuscript and support, including a separate computational route to
coverage and separation. Robert Barritz directed the project and retains
responsibility for release and corrections. No qualified human
mathematical examination is documented.

\subsection{Tools and computational resources}
The reference run used CPython 3.14.6, NetworkX 3.6.1 and C\# compiled
with the 64-bit Windows .NET Framework compiler. Python uses exact
integers and the C\# arithmetic is checked. The replay shares the
mathematical reduction and uses a separate ideal-prefix calculation.
The report records the reference environment and resource bounds.

\subsection{Reproducibility and supporting material}
The versioned record for the paper and support is
\href{https://doi.org/10.5281/zenodo.24061180}{doi:10.5281/zenodo.24061180}.
The support ZIP \nolinkurl{Height_three_P_partition_cutoff_V1_support.zip}
contains the exact input data, executable checks and reproduction
instructions. Start with \texttt{README.md} for the assurance record and the
\emph{Verification and Reproducibility Report} at
\par\nobreak\noindent
\nolinkurl{report/Verification_and_reproducibility_report_V1.pdf}.

\subsection{Reuse and declarations}
Original material is offered under CC0 1.0 Universal. Cited works retain
their applicable rights.

\subsection{Corrections}
Report possible corrections at \url{https://tally.so/r/XxVr7O}, identifying
the edition and affected statement. Released editions will be preserved
and substantive corrections linked to the affected version under the
process in \cite{AIMR}.

\end{document}